\documentclass[11pt]{article}
\usepackage[margin=0.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Uniform mismatch coercivity for two long-range Ising heat-bath Lindblad lifts},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}

\newcommand{\D}{\mathcal D}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\sech}{\operatorname{sech}}
\title{Uniform mismatch coercivity for two long-range Ising heat-bath Lindblad lifts}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Two quantum Lindblad extensions of the same classical heat-bath dynamics need not share its relaxation gap. We compare coherent and fully input-pattern-resolved jumps for the zero-field ferromagnetic Ising model on finite open squares with summable power-law interactions. All ordered matrix units split into invariant mismatch blocks, reversible after a cut-Gibbs similarity. A fixed crossed nearest-neighbor edge pairs configurations to control crossed-field cancellations, proving uniform positive coercivity of every proper nonempty mismatch block. Under a uniform Dobrushin condition the resolved lift has a size-independent gap, whereas the coherent gap is exactly $2Nm$ in an explicit weak-dephasing regime ($N$ spins, rate $m$ per site). At zero dephasing their stationary kernels have dimensions one and two, respectively. The result concerns the stated finite-volume, generally nonlocal generators, not a locality or thermodynamic mixing theorem.
\end{abstract}

\section{Identical population laws, distinct quantum gaps}
A classical spin-flip rate specifies a stochastic transition, but not how different input amplitudes are grouped into a quantum jump. The input-pattern-resolved construction is familiar for finite-range Glauber dynamics; see Cubitt, Lucia, Michalakis and P\'erez-Garc\'ia~\cite[Def.~7.3 and Eqs.~(42)--(45)]{cubitt}. Splitting a coherent amplitude into different resolved jumps changes the generator, not merely its trajectory description. Strong symmetries can lead to nonunique quantum stationary states~\cite{buca}, but identifying one symmetry does not exclude other stationary modes or determine the gap. Here we ask whether a complete mismatch-sector estimate separates the two lifts uniformly in the size of a genuinely long-range square, even though sums of crossed fields may cancel.

Let $\Lambda\subset\mathbb Z^2$ be a finite open square of $N\ge1$ sites and $\Omega=\{-1,1\}^{\Lambda}$. We use Euclidean distance in the dimensionless positive ferromagnetic couplings
\[
 J_{ij}=J_0|i-j|^{-\alpha}\quad(i\ne j),\qquad J_0>0,\ \alpha>2.
\]
Zero external field is fixed, and inverse temperature is absorbed into $J_{ij}$. The energy and Gibbs probability are
\[
 H(\sigma)=-\sum_{i<j}J_{ij}\sigma_i\sigma_j,
 \qquad \pi(\sigma)=Z_{\rm cl}^{-1}e^{-H(\sigma)}.
\]
Here $i<j$ means any fixed ordering of the sites. Define the uniform field bound and high-temperature margin by
\begin{equation}\label{Bq}
 B=J_0\sum_{x\in\mathbb Z^2\setminus\{0\}}|x|^{-\alpha}<\infty,
 \qquad q=\sup_{\Lambda}\max_i\sum_{j\ne i}\tanh J_{ij}<1.
\end{equation}
The sup-norm shell $\|x\|_\infty=r$ contains $8r$ lattice sites, with $|x|\ge r$, so $B\le8J_0\sum_{r\ge1}r^{1-\alpha}$. The strict uniform condition in \eqref{Bq} is stronger than a disparate set of finite-square estimates approaching one. For $\sigma^i$ the flip at site $i$, take actual heat-bath rates at attempt frequency $\gamma_0>0$:
\begin{equation}\label{rates}
 h_i(\sigma)=\sum_{j\ne i}J_{ij}\sigma_j,\qquad
 w_i(\sigma)=\frac{\gamma_0}{2}[1-\tanh(\sigma_i h_i(\sigma))],
 \qquad w_*=\frac{\gamma_0}{2}(1-\tanh B)>0.
\end{equation}
Then $|h_i|\le B$ and $w_*\le w_i\le\gamma_0$. The classical backward generator is
\begin{equation}\label{classical}
 (Qf)(\sigma)=\sum_i w_i(\sigma)[f(\sigma^i)-f(\sigma)] .
\end{equation}
Classical populations are column vectors, so evolve by $Q^T$.

On $(\mathbb C^2)^{\otimes N}$ let $X_i,Z_i$ be Pauli operators and let $w_i(Z)$ be diagonal in the computational basis $|\sigma\rangle$ with eigenvalues $w_i(\sigma)$. Write $\D[A]\rho=A\rho A^\dagger-\{A^\dagger A,\rho\}/2$. The coherent and resolved jump lists respectively are
\begin{align}
 L_i&=X_i\sqrt{w_i(Z)},\label{coherent}\\
 L_{i,a}&=\sqrt{w_i(a)}\, X_i |a\rangle\langle a|,
 \qquad a\in\Omega.\label{resolved}
\end{align}
The two Lindblad generators $\mathcal L_{\rm coh},\mathcal L_{\rm res}$ sum $\D$ over the respective lists and each adds $m\sum_i\D[Z_i]$, $m\ge0$. No Hamiltonian is included. The resolved projector specifies the \emph{complete} input configuration, including site $i$. As all true long-range $J_{ij}$ are nonzero, it is a global input-pattern resolution, not a finite-neighborhood approximation or merely a measurement of the numerical value of the field. Even the coherent operator depends on distant spins; strict locality of either lift is not assumed.

Let $\Pi=\operatorname{diag}\pi$ and $U=\prod_i X_i$ be the global spin flip. In the unique stationary state cases called primitive below, the gap is the smallest strictly positive decay rate $-\operatorname{Re}\lambda$ over all nonzero spectral values. We separately describe the degenerate stationary kernel at zero coherent dephasing.

\begin{theorem}\label{main}
Define
\begin{equation}\label{constants}
 \delta_D=\gamma_0(1-q),\qquad
 \kappa_0=\frac{\gamma_0 J_0^2}{8}\sech^4 B,\qquad
 c_* =\min\left\{\frac{\kappa_0}{1+2e^{2B}},\frac{w_*}{2}\right\}>0.
\end{equation}
Both lifts have exactly the same autonomous population dynamics $Q^T$ for every initial density operator. Their complete spectra are real and diagonalizable. For the invariant blocks labelled by mismatch subsets $D\subseteq\Lambda$:
\begin{enumerate}
\item The empty block is $Q^T$ with classical gap $\lambda_{\rm cl}\ge\delta_D$. Every coherent proper nonempty mismatch block has eigenvalues at most $-c_*-2m|D|$, uniformly over all squares and such $D$. The all-flip coherent block is exactly $Q^T-2Nm I$.
\item Every resolved nonempty block is diagonal, with exact eigenvalues
\begin{equation}\label{resolvedspec}
 -\frac12\sum_i[w_i(\sigma)+w_i(\sigma^D)]-2m|D|,\qquad \sigma\in\Omega,
\end{equation}
where $\sigma^D$ flips the spins in $D$. The resolved lift is primitive for all $m\ge0$ and
\begin{equation}\label{resolvedgap}
 \gap(\mathcal L_{\rm res})\ge\min\{\delta_D,Nw_*+2m\}
 \ge\min\{\delta_D,w_*\}>0.
\end{equation}
\item The coherent lift is primitive for $m>0$ and
\begin{equation}\label{weakgap}
 0<2Nm\le\min\{\delta_D,c_*\}
 \quad\Longrightarrow\quad
 \gap(\mathcal L_{\rm coh})=2Nm .
\end{equation}
At $m=0$ the coherent kernel is exactly $\operatorname{span}_{\mathbb C}\{\Pi,\Pi U\}$, with all fixed density matrices $\Pi(I+sU)$, $s\in[-1,1]$ real. The resolved kernel is exactly $\operatorname{span}_{\mathbb C}\{\Pi\}$, including at $m=0$.
\end{enumerate}
For $N=1$ the proper-mismatch statement is vacuous. All constants in the lower bounds are independent of $N$ and the mismatch geometry.
\end{theorem}

\section{Full quantum blocks and exact reversible form}
Every ordered basis matrix unit lies in precisely one mismatch block:
\[
 E_{\sigma,D}=|\sigma\rangle\langle\sigma^D|,
 \qquad D\subseteq\Lambda,\quad \sigma\in\Omega.
\]
There are $2^N$ such blocks of dimension $2^N$, giving all $4^N$ matrix units. Direct action of \eqref{coherent} on both legs recycles to $E_{\sigma^i,D}$ with amplitude $c_i(\sigma)=\sqrt{w_i(\sigma)w_i(\sigma^D)}$. The sum of jump effects is $w_i(Z)$ at site $i$ in both lifts, so the anticommutator contributes loss $l_i(\sigma)=[w_i(\sigma)+w_i(\sigma^D)]/2$. Dephasing contributes $m(\sigma_i(\sigma^D)_i-1)$ per site, hence exactly $-2m|D|$ in either lift. In column orientation, identifying $E_{\sigma,D}$ with basis vector $e_\sigma$, the coherent block is therefore
\begin{equation}\label{block}
 M_D e_\sigma=\sum_i c_i(\sigma)e_{\sigma^i}
       -\left[\sum_i l_i(\sigma)+2m|D|\right]e_\sigma .
\end{equation}
A resolved recycling term requires both legs to have the same complete input $a$. For $D\ne\varnothing$ this is impossible; the anticommutators and dephasing are unchanged. This gives precisely \eqref{resolvedspec}. For $D=\varnothing$ either list recycles with $c_i=l_i=w_i$, giving $M_\varnothing=Q^T$. No other block feeds the empty block. The equality of population dynamics thus holds without restrictions on the initial coherences.

Detailed balance at the actual rates follows from
\[
 \frac{w_i(\sigma)}{w_i(\sigma^i)}=e^{-2\sigma_i h_i(\sigma)}
 =\frac{\pi(\sigma^i)}{\pi(\sigma)} .
\]
Use the strictly positive normalized cut Gibbs weight
\begin{equation}\label{mu}
 \mu_D(\sigma)=\frac{\sqrt{\pi(\sigma)\pi(\sigma^D)}}
                         {\sum_{\xi\in\Omega}\sqrt{\pi(\xi)\pi(\xi^D)}} .
\end{equation}
Its exponent retains exactly the bonds with both sites in $D$ or both outside $D$; crossed bonds cancel in the average of the two Gibbs exponents. The two balance identities multiplied and square-rooted give
\begin{equation}\label{balance}
 \mu_D(\sigma)c_i(\sigma)=\mu_D(\sigma^i)c_i(\sigma^i),\qquad
 \frac{\mu_D(\sigma)}{\mu_D(\sigma^i)}\le e^{2B},\qquad c_i(\sigma)\ge w_* .
\end{equation}
The bound on the weight ratio uses only a single-site flip in the cut Gibbs exponent, not a comparison of the full cut law and original Gibbs law, which could cost exponentially in system size.

For $R=\operatorname{diag}\mu_D$ one has $M_D R=R M_D^T$, so $R^{-1/2}M_D R^{1/2}$ is real symmetric. In backward orientation the transpose of \eqref{block} is a reversible jump generator with rates $c_i$ minus the nonnegative killing and constant dephasing shift:
\begin{equation}\label{kill}
 K_D(\sigma)=\sum_i(l_i(\sigma)-c_i(\sigma))
   =\frac12\sum_i\big[\sqrt{w_i(\sigma)}-\sqrt{w_i(\sigma^D)}\big]^2 .
\end{equation}
For arbitrary complex $f$ in $\ell^2(\mu_D)$ the exact quadratic form is
\begin{align}
 -\langle f,M_D^T f\rangle_{\mu_D}
 &=\frac12\sum_{\sigma,i}\mu_D(\sigma)c_i(\sigma)
             |f(\sigma^i)-f(\sigma)|^2 \notag\\
 &\quad+\sum_\sigma\mu_D(\sigma)K_D(\sigma)|f(\sigma)|^2
        +2m|D|\,\|f\|_{\mu_D}^2 .\label{form}
\end{align}
The equality follows by expanding the squared differences and using \eqref{balance}. The factor $1/2$ counts each undirected configuration edge once. The resolved nonempty blocks are already real diagonal. Together with reversible classical population dynamics, these transformations yield a real diagonalizable complete spectrum for both lifts, counting all multiplicities. In particular, form estimates in \eqref{form} bound every eigenvalue of the full coherent block.

\section{Uniform coercivity despite crossed-field cancellation}
For a proper nonempty $D$, connectedness of the nearest-neighbor square graph gives a nearest-neighbor edge $(i,j)$ crossing $D$. Fix this one edge, of coupling $J_{ij}=J_0$, for the whole block. At site $i$ split the signed field into terms from the same and opposite side of the mismatch cut:
\begin{align*}
 A_i(\sigma)&=\sum_{k\ne i:\,1_D(k)=1_D(i)} J_{ik}\sigma_i\sigma_k,\\
 C_i(\sigma)&=\sum_{k:\,1_D(k)\ne1_D(i)} J_{ik}\sigma_i\sigma_k .
\end{align*}
The two legs in \eqref{block} have signed fields $A_i+C_i$ and $A_i-C_i$, respectively. In a long-range square, $C_i$ is a signed sum and can vanish at particular configurations, even for a nonzero nearest-neighbor crossed bond. A pointwise argument that this selected field is always separated from zero would be invalid.

Instead, pair configurations by the fixed involution $\sigma\mapsto\sigma^j$. Its two endpoints have
\[
 C_i(\sigma^j)=C_i(\sigma)-2J_0\sigma_i\sigma_j,qquad
 \max\{|C_i(\sigma)|,|C_i(\sigma^j)|\}\ge J_0 .
\]
Thus each unordered pair contains a good endpoint $g$ with $|C_i(g)|\ge J_0$. At that endpoint both $A_i\pm C_i$ lie in $[-B,B]$. Using $\tanh'\ge\sech^2 B$ there and the exact rates,
\begin{align*}
 |w_i(g)-w_i(g^D)|
 &=\frac{\gamma_0}{2}|\tanh(A_i+C_i)-\tanh(A_i-C_i)|\\
 &\ge \gamma_0 J_0\sech^2 B .
\end{align*}
By $w_i\le\gamma_0$ and the exact square-root difference identity, the single-site contribution to \eqref{kill} gives
\begin{equation}\label{goodkill}
 K_D(g)\ge
 \frac{|w_i(g)-w_i(g^D)|^2}{2[\sqrt{w_i(g)}+\sqrt{w_i(g^D)}]^2}
 \ge \frac{\gamma_0 J_0^2}{8}\sech^4 B=\kappa_0 .
\end{equation}

Let $b$ denote the other endpoint (either choice of $g$ suffices if both are good), abbreviating $\mu_D$ by $\mu$. For complex $f$, apply $|f(b)|^2\le2|f(g)|^2+2|f(b)-f(g)|^2$ and \eqref{balance}--\eqref{goodkill}. This yields the key paired inequality
\begin{align}
 \mu(g)|f(g)|^2+\mu(b)|f(b)|^2
 &\le (1+2e^{2B})\mu(g)|f(g)|^2
       +2\mu(b)|f(b)-f(g)|^2\notag\\
 &\le \frac{1+2e^{2B}}{\kappa_0}\mu(g)K_D(g)|f(g)|^2
       +\frac{2}{w_*}\mu(b)c_j(b)|f(b)-f(g)|^2 .\label{pair}
\end{align}
The first term on the last line is proportional to killing at the good endpoint and the second to the actual reversible edge energy. Since the same spin $j$ is flipped throughout the block, the unordered pairs partition the configuration space; no good endpoint is counted twice. Each paired edge weight $\mu(b)c_j(b)$ appears exactly once in the first term of \eqref{form}, by detailed balance and its factor $1/2$. Multiply \eqref{pair} by $c_*$ and sum these pairs. Dropping all other nonnegative contributions and retaining dephasing,
\begin{equation}\label{coercivity}
 -\langle f,M_D^T f\rangle_{\mu_D}\ge
        (c_*+2m|D|)\|f\|_{\mu_D}^2 .
\end{equation}
The estimate uses only the one-site cut-Gibbs ratio and the true reversible configuration edge, not a size-dependent equivalence of measures. It establishes uniform coercivity for each proper nonempty mismatch, without a pointwise lower bound on $K_D$ at every configuration or any concentration assumption. The argument in this section alone requires bounded fields and a connected spanning family of bonds with strength bounded below; high temperature in \eqref{Bq} is needed for the classical sector, not for \eqref{coercivity}.

\section{Classical gap and global mismatch}
For completeness the uniform bound on the full classical population gap follows by direct heat-bath coupling, as in the Dobrushin Poincar\'e framework~\cite{wu}. At independent rate-$\gamma_0$ clocks resample site $i$ with plus probability $(1+\tanh h_i(\sigma))/2$; the actual flip probability yields \eqref{rates}. Use common clocks and common uniform random numbers for two copies. If only site $j$ differs, the total variation distance of the two Bernoulli conditionals at $i\ne j$ is bounded by
\[
 \frac{\tanh(x+J_{ij})-\tanh(x-J_{ij})}{2}\le\tanh J_{ij}.
\]
Indeed the difference is maximal at $x=0$, as seen from the product of coshes in the denominator. Telescoping over all differing input sites bounds the conditional probability of a new mismatch at $i$ by $\sum_{j\ne i}\tanh J_{ij}\,1_{\sigma_j\ne\tau_j}$. Consequently the Hamming-distance coupled drift is bounded by
\[
 \gamma_0\left[-d_H(\sigma,\tau)+
    \sum_{j:\sigma_j\ne\tau_j}\sum_{i\ne j}\tanh J_{ij}\right]
 \le-\delta_D d_H(\sigma,\tau).
\]
The column sum equals the corresponding row sum by symmetry of the couplings, so the uniform $q$ applies. Taking expectations and using Gr\"onwall gives
\begin{equation}\label{coupling}
 \mathbb E d_H(\sigma_t,\tau_t)\le e^{-\delta_D t}d_H(\sigma_0,\tau_0).
\end{equation}
All individual flip rates are positive, so the classical finite hypercube chain has a simple stationary state, and reversibility gives real eigenvalues. For every nonconstant eigenfunction $f$ with eigenvalue $-\lambda$, choose starting configurations $\sigma,\tau$ with distinct $f$ values. The finite Hamming Lipschitz constant gives
\[
 e^{-\lambda t}|f(\sigma)-f(\tau)|
 \le \operatorname{Lip}(f)e^{-\delta_D t}d_H(\sigma,\tau).
\]
Let $t\to\infty$ at fixed finite square to conclude $\lambda\ge\delta_D$. This controls the full classical spectrum, not only magnetization. The prefactor can grow with system size; no thermodynamic mixing-time estimate is deduced from this argument.

In the all-flip mismatch $D=\Lambda$ the two legs are $\sigma,-\sigma$. Zero-field symmetry makes $w_i(-\sigma)=w_i(\sigma)$, hence $c_i=l_i=w_i$ in \eqref{block}. Thus
\begin{equation}\label{allflip}
 M_\Lambda=Q^T-2NmI .
\end{equation}
Its simple upper eigenvalue is $-2Nm$ with eigenoperator
\[
 \Pi U=\sum_\sigma\pi(\sigma)|\sigma\rangle\langle-\sigma|.
\]
Every other all-flip eigenvalue is a shifted nonzero classical value. Combining \eqref{coercivity} and the classical gap with \eqref{allflip} proves \eqref{weakgap}: in the stated cap no other sector can have a smaller positive decay rate. The proof is a comparison of the entire finite-dimensional quantum spectrum, not a classical or truncated approximation. For arbitrary $m>0$, even outside this cap, every nonempty coherent block strictly decays, and the empty block has unique faithful stationary state $\Pi$.

For the resolved lift every nonempty eigenvalue \eqref{resolvedspec} is at most $-Nw_*-2m|D|\le-Nw_*-2m$, which gives \eqref{resolvedgap} and a unique faithful stationary state for all $m\ge0$. For both unique-state cases, real diagonalizable spectra with strictly negative nonzero eigenvalues imply convergence to $\Pi$ on density matrices, uniformly over the compact finite-dimensional density-matrix set at each fixed $N$. Since the smallest eigenvalue of $\Pi$ is strictly positive, the channel is positivity improving for sufficiently large time, i.e., primitive. This is a finite-volume argument.

At $m=0$ the coherent kernel has one simple stationary eigenvector in the empty block and one in the all-flip block; \eqref{coercivity} excludes all others. It is therefore exactly $\operatorname{span}_{\mathbb C}\{\Pi,\Pi U\}$. We have $U^2=I$, $[U,\Pi]=0$, and $U$ has both eigenvalue signs, since it swaps the two configurations of every global-flip pair. The two kernel basis matrices are Hermitian and have traces one and zero, respectively. Trace one and Hermiticity require $\Pi(I+sU)$ with real $s$. Because $\Pi$ is faithful and commutes with $U$, positivity is equivalent to $|s|\le1$. Conversely these are all stationary density matrices. The resolved kernel remains one-dimensional. This proves all claims of Theorem~\ref{main}, without referring to a unique-state gap at the degenerate coherent endpoint.

\section{Checks, relation to prior work, and limitations}
Two complementary small-square diagnostics accompany the source. The first uses a $2\times2$ square with $\alpha=4$, $J_0=1/20$, $\gamma_0=1$. The diagonal bond is $J_0/4$. It enumerates exact rational signed crossed fields, finding sixteen cancellations of the selected field. It constructs both full $256\times256$ superoperators directly from their jump lists, numerically compares every mismatch block and checks kernels and weak dephasing. The shell estimate gives $B\le0.6$ and $q\le B$. The declared $c_*\simeq2.07104\times10^{-5}$ and selected $2Nm\simeq5.17760\times10^{-6}$ agree with the numerical coherent gap, while the resolved numerical gap is about $0.887917$. These finite eigenvalues are not rigorous enclosures and do not establish a uniform theorem.

A second diagnostic uses the exact algebraic example $\exp(J_0/2)=101/100$ at $\alpha=4$, $\gamma_0=1$. Then exponentials of the bond strengths appearing in the rates and Gibbs ratios are rational; jump amplitudes are positive square roots of rationals. Direct action on every ordered matrix unit of both jump lists, every cut-Gibbs balance identity, and $112$ rational paired positive-semidefinite forms are verified exactly, with sixteen crossed-field cancellations. Conservative rational constants verify the weak-dephasing cap in that example. The analytic coercivity \eqref{coercivity} and comparison \eqref{allflip}, not the diagnostics, prove the results at arbitrary size and allowed couplings.

The resolved construction generalizes the input-pattern embedding described in \cite{cubitt} to the specified complete long-range patterns; their locality and stability methods do not establish a locality theorem here. The Dobrushin inequality is classical; \eqref{coupling} proves the required rate with the present attempt frequency without importing a finite-range relaxation formula. The strong-symmetry perspective of \cite{buca} explains the global-flip candidate. The additional step here is a full invariant-block calculation and paired Dirichlet-plus-killing control that excludes extra stationary or slow proper-mismatch sectors even when multiple crossed fields cancel. The resulting disparity between the two quantum lifts is possible despite identical population records.

The bounds assume zero field, actual summable couplings, the stated complete input resolution including the flipped spin, and no Hamiltonian. The exact weak gap is a sufficient regime scaling $m\le\min(\delta_D,c_*)/(2N)$, not a formula at arbitrary dephasing or at fixed $m$ in the thermodynamic limit. Nothing is asserted about truncated patterns, field-value binning, monitored or feedback evolution, generic dissipative phase transitions, nonsummable interactions, hardware, or local propagation bounds. This is a spectral statement for the specified finite quantum generators.

The companion one-dimensional homogeneous and weak-link comparison now appears in \cite{taochain}; the present paper treats the distinct two-dimensional long-range model and its crossed-field cancellation problem.

{\small\noindent\textbf{Use of AI and contact.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X.\par}


\clearpage
\begingroup\small
\begin{thebibliography}{9}
\bibitem{cubitt} T. S. Cubitt, A. Lucia, S. Michalakis and D. P\'erez-Garc\'ia, \emph{Stability of local quantum dissipative systems}, \href{https://arxiv.org/abs/1303.4744}{arXiv:1303.4744}, Def.~7.3 and Eqs.~(42)--(45).
\bibitem{wu} L. Wu, \emph{Poincar\'e and transportation inequalities for Gibbs measures under the Dobrushin uniqueness condition}, \href{https://arxiv.org/abs/math/0611635}{arXiv:math/0611635}.
\bibitem{buca} B. Bu\v{c}a and T. Prosen, \emph{A note on symmetry reductions of the Lindblad equation}, New J. Phys. 14, 073007 (2012); \href{https://arxiv.org/abs/1203.0943}{arXiv:1203.0943}.
\bibitem{taochain} L. Tao, \emph{Identical Glauber populations and distinct quantum relaxation gaps: homogeneous and weak-link Ising chains}, \href{https://hexagonmath.org/2701.01195v1}{Hexagon 2701.01195v1} (2027).
\end{thebibliography}
\endgroup
\end{document}